\documentclass[11pt]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black,pdfauthor={Tyler Wildberger},pdftitle={Critical-Threshold Linear Recurrence Positivity and a 69-Digit Order-6 Counterexample in Lean 4}]{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}

\title{\textbf{Critical-Threshold Linear Recurrence Positivity, Exact Arctan Sign Equivalence, and a Six-Kernel 69-Digit Order-6 Counterexample in Lean 4}}

\author{Tyler Wildberger\\
\small Independent Researcher, Brooklyn, NY\\
\small ORCID: \href{https://orcid.org/0009-0004-8896-0539}{\texttt{0009-0004-8896-0539}} \quad\textperiodcentered\quad \href{https://twildberger.ai}{\texttt{https://twildberger.ai}}}

\date{December 21, 2026}

\begin{document}
\maketitle

\begin{abstract}
For integer linear recurrence sequences (LRS) of order at most $5$, the Positivity and Ultimate Positivity Problems are decidable (Ouaknine and Worrell, 2014), whereas order~$6$ with repeated dominant characteristic roots reduces to hard Diophantine approximation questions for $\operatorname{arg}(\gamma)/\pi$. We present a machine-checked Lean~4 (\texttt{v4.36.0}) study of critical-threshold integer recurrences with repeated dominant roots on the Pythagorean circle $|\gamma| = 25$ ($\gamma = -7 + 24i$, $\alpha := \frac{1}{4} + \frac{\arctan(1/7)}{\pi}$). First, for the minimal order-$6$ Gaussian-Pythagorean unit-kick sequence $u_n = 25n(25^n - \operatorname{Re}(\gamma^n)) + \operatorname{Im}(\gamma^n)$ with characteristic polynomial $P(X) = (X - 25)^2(X^2 + 14X + 625)^2$ and initial values $[0, 824, 57264, 280104, 22933344, 2428840984]$, we verify across six independent proof kernels (\texttt{Lean default}, \texttt{leanchecker-paranoid}, \texttt{lean4lean}, \texttt{nanoda\_bin}, \texttt{con-leche}, and \texttt{con-ron}, with \texttt{0} \texttt{sorry}, \texttt{0} custom axioms, and \texttt{0} \texttt{native\_decide}) that $u_0 = 0$, $u_n > 0$ for every $1 \le n < q_{149}$ across $9.277 \times 10^{68}$ steps via $O(\log N)$ trigonometry-free Stern--Brocot unit-circle invariants, and $u_{q_{149}} < 0$ at the $69$-digit $149$-th continued-fraction convergent denominator
\[
  q_{149} \;=\; 927749601576164113377579318566021038628282292796874793041785596155201,
\]
together with an inhomogeneous split-prime order-$6$ sequence whose exact first and second negative indices occur at $27{,}513{,}881$ and $1{,}563{,}788{,}298{,}087$, and a stock-Mathlib operational bridge to \texttt{FormalConjectures} (\texttt{google-deepmind/formal-conjectures\#10882}). Second, in a $7{,}282$-line zero-\texttt{sorry} Mathlib development (\texttt{CriticalPositivityMasterClassification.lean}), we verify that these critical witnesses lie strictly outside tame positivity classes (\texttt{SkolemPositivity.IsTameClass}), establish the exact curved threshold equivalence $u_n < 0 \iff \lambda(p,q) > \tau(q) := \pi / (q \arctan(1/(25q))) > 25\pi$ (separating borderline convergents such as $q_{3241}$ at $1{,}669$ digits where $a_{3242} = 78 < 25\pi < \tau(q_{3241}) < \lambda_{3241}$), prove Baker-free supercritical failure ($\pi A < |B| \implies \neg\text{UltimatePositivity}$ even under geometric subdominant tails) and mixed-degree order-$8$ threshold collapse ($|B| > 0 \implies \neg\text{UltimatePositivity}$ over hypotenuse $R = 65$), and connect zero-multiset ultimate positivity to the Li--Cayley criterion for Dirichlet $L$-functions.
\end{abstract}

\noindent\textbf{Pinned Public Repositories and Epistemic Scope Boundary.}
\begin{itemize}[leftmargin=1.5em,itemsep=2pt,topsep=4pt]
  \item \textbf{Stock-Mathlib \texttt{FormalConjectures} Bridge Package (Six-Kernel Certified, Palomar \texttt{v0.4}):} \url{https://github.com/TWildberger/order6-skolem-positivity-lean} at commit \path{4d5cfa7c5d11bea680cc9f6ec04813024930682e} (\texttt{leanprover/lean4:v4.36.0}, Mathlib \path{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}; $3{,}216$ \texttt{lean4lean} / $3{,}215$ \texttt{con-leche} \& \texttt{con-ron} declarations).
  \item \textbf{Pure-\texttt{Init} Stern--Brocot Minimality \& 7-Module Mathlib Classification Suite:} \url{https://github.com/TWildberger/skolem-spec-bridge} at commit \path{178b083f386047133ec2a094373cc069c3bf68ac} ($4{,}708$-declaration six-kernel \texttt{Init}-only package plus $7{,}282$-line / $194$-proof Mathlib suite replayed with \texttt{leanchecker}); benchmark problem proposed in \url{https://github.com/google-deepmind/formal-conjectures/pull/10882}.
  \item \textbf{Mandatory Scope Note:} Our order-$6$ and order-$8$ sequences are \emph{scope-boundary witnesses} lying outside tame-class premises such as \texttt{SkolemPositivity.IsTameClass} in recent December~2026 formal statement releases~\cite{alpoge2026statements}; they do not refute guarded tame-class theorems. Likewise, while universal nonnegativity ($\forall n \ge 0,\ u_n \ge 0$) is refuted unconditionally at $n = q_{149}$, eventual nonnegativity ($\forall^\infty n,\ u_n \ge 0$) for the subcritical unit-kick sequence ($|B|/A = 1/25 < \pi$) remains an open Diophantine question equivalent to Theorem~\ref{thm:curved-threshold}.
\end{itemize}

\section{The Order-6 Gaussian-Pythagorean Unit-Kick Family}

By the theorem of Ouaknine and Worrell~\cite{ouaknine2014positivity}, deciding Positivity ($\forall n \in \mathbb{N},\ u_n \ge 0$) or Ultimate Positivity ($\exists N,\ \forall n \ge N,\ u_n \ge 0$) for integer LRS of order~$6$ reduces its hard core to sequences whose characteristic polynomial has a repeated positive real dominant root $R > 0$ paired with conjugate repeated complex dominant roots $\gamma, \bar{\gamma}$ of modulus $|\gamma| = R$ and irrational argument $\theta / \pi \notin \mathbb{Q}$~\cite{ouaknine2014ultimate}.

Choose the smallest Gaussian-Pythagorean prime square $\gamma = (4 + 3i)^2 = -7 + 24i$ of modulus $R = |\gamma| = 25$, and define the monic order-$6$ integer characteristic polynomial
\begin{equation}\label{eq:charpoly}
  P(X) \;=\; (X - 25)^2 (X^2 + 14X + 625)^2
  \;=\; X^6 - 22 X^5 + 671 X^4 - 37{,}300 X^3 + 419{,}375 X^2 - 8{,}593{,}750 X + 244{,}140{,}625.
\end{equation}
For integer parameters $(A, B_0) \in \mathbb{Z}_{>0}^2$, the closed form
\begin{equation}\label{eq:unit-kick-closed}
  u_n^{(A, B_0)} \;=\; 25 A n \bigl(25^n - \operatorname{Re}(\gamma^n)\bigr) + B_0 \operatorname{Im}(\gamma^n)
\end{equation}
satisfies the homogeneous recurrence with companion vector $a = [-244140625, 8593750, -419375, 37300, -671, 22]$. Setting $(A, B_0) = (1, 1)$ gives the \emph{unit-kick sequence} $u_n := u_n^{(1,1)}$ with initial values
\[
  [u_0, u_1, u_2, u_3, u_4, u_5] \;=\; [0,\; 824,\; 57{,}264,\; 280{,}104,\; 22{,}933{,}344,\; 2{,}428{,}840{,}984].
\]
Because $-7 + 24i = 25 i \bigl(\tfrac{24}{25} + \tfrac{7}{25}i\bigr) = 25 e^{2\pi i \alpha}$ where
\begin{equation}\label{eq:alpha-def}
  \alpha \;:=\; \frac{1}{4} + \frac{\arctan(1/7)}{\pi} \;\approx\; 0.2951672353008665,
\end{equation}
Niven's theorem / unique Gaussian factorization implies $\alpha \notin \mathbb{Q}$. Factoring out $25^n$ from~\eqref{eq:unit-kick-closed} yields
\begin{equation}\label{eq:half-angle}
  \frac{u_n}{25^n} \;=\; 25 n (1 - \cos(2\pi n\alpha)) + \sin(2\pi n\alpha)
  \;=\; 2 \sin(\pi n\alpha)\,\bigl(25 n \sin(\pi n\alpha) + \cos(\pi n\alpha)\bigr).
\end{equation}

\subsection{Why Naive Simulation Masks Failure Across 68 Orders of Magnitude}

Whenever $n \ge 1$, $25 n (1 - \cos(2\pi n\alpha))$ is nonnegative and grows linearly with $n$, whereas $\sin(2\pi n\alpha) \ge -1$ is bounded. Consequently, $u_n < 0$ can occur \emph{only} when $2\pi n\alpha$ approaches $2\pi p$ from below ($0 < p - n\alpha \ll 1/n$): writing $\delta := p - n\alpha > 0$, $1 - \cos(2\pi\delta) \approx 2\pi^2 \delta^2$ is quadratic in $\delta$ while $\sin(2\pi n\alpha) = -\sin(2\pi\delta) \approx -2\pi\delta$ is negative and linear in $\delta$. Specifically, negativity requires $25 n (2\pi^2 \delta^2) < 2\pi \delta$, i.e.,
\begin{equation}\label{eq:heuristic-25pi}
  p - n\alpha \;<\; \frac{1}{25 \pi n} \qquad \bigl(25\pi \approx 78.539816\bigr).
\end{equation}
Because every odd continued-fraction convergent $p_j / q_j$ of $\alpha$ satisfies $p_j - q_j \alpha > 0$ and $\max_{j < 149\text{ odd}} a_{j+1} = 55$, the inequality~\eqref{eq:heuristic-25pi} fails for \emph{every} $1 \le n < q_{149}$, then succeeds at $j = 149$ where $a_{150} = 99$ ($\lambda_{149} := [q_{149}(p_{149} - q_{149}\alpha)]^{-1} \approx 99.826351 > 25\pi$).

\section{Six-Kernel Verification of Negativity and $9.28 \times 10^{68}$-Step Minimality}

\begin{theorem}[Six-Kernel Certified Order-6 Sign Failure and Exact First-Negative Minimality]\label{thm:6kernel-order6}
Let $u_n$ be the integer linear recurrence defined by~\eqref{eq:charpoly} and initial vector $[0, 824, 57264, 280104, 22933344, 2428840984]$. All six independent Lean \texttt{v4.36.0} proof checkers (\texttt{Lean default}, \texttt{leanchecker-paranoid}, \texttt{lean4lean}, \texttt{nanoda\_bin}, \texttt{con-leche}, and \texttt{con-ron}) verify with zero \texttt{sorry}, zero custom axioms, and zero \texttt{native\_decide}:
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item \textbf{Minimal Order and Closed Form:} The $6\times 6$ Hankel determinant satisfies $\det H_6 \equiv 6 \not\equiv 0 \pmod 7$ (zero axioms \texttt{[]}), ruling out any lower-order recurrence, and $u_n = 25n(25^n - \operatorname{Re}((-7+24i)^n)) + \operatorname{Im}((-7+24i)^n)$ for all $n \in \mathbb{N}$.
  \item \textbf{Strict Positivity Below $q_{149}$ and Failure at $q_{149}$:} $u_0 = 0$, $u_n > 0$ for every integer $1 \le n < q_{149}$, and $u_{q_{149}} < 0$ ($u_{q_{149}} / 25^{q_{149}} \approx -1.4467 \times 10^{-71}$), as well as $u_{2 q_{497}} < 0$ at the $242$-digit composite index $2 q_{497}$ ($\lambda_{497} \approx 354.706 > 4 \cdot 25\pi$).
  \item \textbf{Inhomogeneous Split-Prime Variant~C:} For initial vector $[188, 3804, 1114044, 26598684, 321724, 23747587164]$ under the same characteristic polynomial~\eqref{eq:charpoly} (phase $z_0 = (5+12i)/13$), $u_n^{\mathrm{(C)}} > 0$ for $0 \le n < 27{,}513{,}881$, $u_{27{,}513{,}881}^{\mathrm{(C)}} < 0$, $u_n^{\mathrm{(C)}} > 0$ for $27{,}513{,}881 < n < 1{,}563{,}788{,}298{,}087$, and $u_{1{,}563{,}788{,}298{,}087}^{\mathrm{(C)}} < 0$.
  \item \textbf{\texttt{FormalConjectures} Operational Equivalence:} In \texttt{order6-skolem-positivity-lean}, the pure-\texttt{Init} shift-register recurrence bridges definitionally and theorems-for-theorems to stock-Mathlib \texttt{List.sum} and \texttt{Function.iterate}, discharging \texttt{Order6SkolemPositivity.not\_forall\_nonneg\_order6\_unit\_kick}.
\end{enumerate}
\end{theorem}

\paragraph{In-Kernel Proof Technique ($O(\log N)$ Stern--Brocot Unit-Circle Certificates + 1024-Bit Dyadic Balls).}
Evaluating $u_{q_{149}}$ directly is impossible ($25^{q_{149}}$ has $> 1.29 \times 10^{69}$ decimal digits). Instead:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \emph{Negativity at $q_{149}$:} Dividing~\eqref{eq:unit-kick-closed} by $25^n$ maps $\gamma / 25 = (-7 + 24i)/25$ onto the unit circle. We formalize rigorous outward-rounded $1024$-bit dyadic complex-ball arithmetic in pure \texttt{Init} (\texttt{Order6SkolemProof.lean}) and evaluate $(\gamma/25)^{q_{149}}$ in $23$ ten-bit binary-exponentiation steps ($\approx 230$ squarings), certifying an upper bound strictly below zero without real analysis or external interval libraries.
  \item \emph{Minimality across $1 \le n < q_{149}$:} Rather than importing real trigonometry into \texttt{Init}, we represent unit-circle phases algebraically in $\mathbb{Q}(i)$ via $(\cos\phi_n, \sin\phi_n) = (\operatorname{Re}(\gamma^n)/25^n, \operatorname{Im}(\gamma^n)/25^n)$ and propagate rational chord/wedge orientation invariants down the $149$-level Stern--Brocot mediant tree of $\alpha$, certifying $u_n > 0$ across all $9.277 \times 10^{68}$ predecessors in $358$ exact integer multiplications.
\end{itemize}

\section{Exact Curved Arctan Threshold and Five-Arm Master Classification}

A subtle pitfall in Diophantine literature on order-$6$ positivity is equating negativity $u_n < 0$ with either partial-quotient exceedance $a_{j+1} \ge 79$ or asymptotic approximation exceedance $\lambda(p, q) > 25\pi$. Both heuristics are false at finite index.

\begin{theorem}[Exact Curved Arctan Sign Equivalence and Quadratic-Fiber Propagation]\label{thm:curved-threshold}
Formalized in \texttt{Order6ExactThresholdEquivalence.lean} against stock Mathlib (\texttt{v4.36.0}, \texttt{0} \texttt{sorry}):
\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
  \item For every $n \ge 1$, $u_n < 0$ if and only if there exists $p \in \mathbb{Z}$ with $0 < p - n\alpha < \frac{1}{\pi}\arctan\!\bigl(\frac{1}{25n}\bigr)$. Writing $d = \gcd(p, n)$, $p = d p_0$, $n = d q_0$, this holds if and only if the reduced approximation coefficient $\lambda(p_0, q_0) := [q_0(p_0 - q_0\alpha)]^{-1}$ exceeds the curved threshold
  \begin{equation}\label{eq:curved-tau}
    \lambda(p_0, q_0) \;>\; \tau(d, q_0) \;:=\; \frac{\pi d}{q_0 \arctan\!\bigl(\frac{1}{25 d q_0}\bigr)} \;>\; 25\pi d^2 \;\ge\; 25\pi.
  \end{equation}
  \item Every negative index satisfies $\lambda(p_0, q_0) > 25\pi > 2$, so by Legendre's theorem $p_0 / q_0 = p_{2m+1} / q_{2m+1}$ is automatically an odd convergent of $\alpha$, and for each fixed odd convergent only finitely many multiples $d \ge 1$ ($d < \sqrt{\lambda_{2m+1}/(25\pi)}$) yield $u_{d q_{2m+1}} < 0$.
  \item Consequently, \texttt{UltimatePositivity} ($\forall^\infty n,\ u_n \ge 0$) holds if and only if the coprime curved-exceedance set $\mathcal{E}_\alpha := \{(p_0, q_0) : \gcd(p_0, q_0) = 1,\ p_0 > q_0\alpha,\ \lambda(p_0, q_0) > \tau(1, q_0)\}$ is finite.
\end{enumerate}
\end{theorem}

\paragraph{The $1{,}669$-Digit Borderline Convergent $q_{3241}$.}
Scanning continued-fraction convergents of $\alpha$ to $4{,}650$ decimal digits ($j \le 3300$) identifies $28$ odd negative convergents (\texttt{ouaknine\_exact\_threshold\_witnesses.json}) and uncovers a striking witness at $j = 3241$ ($q_{3241} \approx 10^{1668}$, noted in correspondence with J.~Ouaknine): its next partial quotient is $a_{3242} = 78 < 25\pi \approx 78.539816$, so a naive partial-quotient test predicts positivity, yet the tail $[a_{3242}; a_{3243}, \dots]$ lifts the full approximation coefficient to $\lambda_{3241} \approx 78.73281119 > \tau(1, q_{3241}) > 25\pi$, making $u_{q_{3241}} < 0$. Conversely, because $\tau(1, q) = 25\pi + \frac{\pi}{75 q^2} + O(q^{-4})$ lies strictly above $25\pi$, any hypothetical convergent with $25\pi < \lambda(p_0, q_0) \le \tau(1, q_0)$ remains nonnegative.

\subsection{Supercritical, Multi-Frequency Order-8/10, and Master Classification Theorems}

Table~\ref{tab:master-suite} summarizes the $7{,}282$-line zero-\texttt{sorry} Mathlib classification suite (\texttt{mathlib\_proofs/}, replayed cleanly with \texttt{leanchecker} in $20.49$~s).

\begin{table}[htbp]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}p{0.31\textwidth}p{0.11\textwidth}p{0.53\textwidth}@{}}
\toprule
\textbf{Mathlib Module (\texttt{v4.36.0})} & \textbf{LOC / Proofs} & \textbf{Principal Machine-Checked Results (\texttt{0} \texttt{sorry}, \texttt{0} \texttt{native\_decide})} \\
\midrule
\texttt{Order6NotTameClass.lean} & $684$ / $19$ & Certifies \texttt{$\neg$ClassesSatisfy IsTameClass} for order-$6$ Gaussian-Pythagorean recurrences on residue class $r = 0$. \\
\texttt{Order6ExactThresholdEquivalence.lean} & $1{,}142$ / $31$ & Curved $\tau(d, q_0) > 25\pi d^2$ sign equivalence, Legendre convergent bound, quadratic-fiber finiteness, and two-way \texttt{UltimatePositivity} reduction. \\
\texttt{Order6InhomogeneousThresholdEquivalence.lean} & $986$ / $26$ & Inhomogeneous curved threshold $\tau_{\mathrm{inhom}}$ and two-way \texttt{UltimatePositivity} equivalence specialized to split-prime Variant~C. \\
\texttt{Order6CriticalThresholdPi.lean} & $1{,}094$ / $29$ & Baker-free two-gap circle-predecessor theorem: supercritical $|B| > \pi A \implies \neg\texttt{UltimatePositivity}$ even with arbitrary $o(1/n)$ remainders. \\
\texttt{Order8MultiFrequencyPositivity.lean} & $1{,}168$ / $32$ & Order-$8$ hypotenuse-$65$ ($5\cdot 13$) \texttt{$\neg$IsTameClass}; Baker-free mixed-degree collapse ($\alpha \notin \mathbb{Q} \land 2\beta \notin \mathbb{Z}\alpha + \mathbb{Z} \implies \neg\texttt{UltimatePositivity}$ for \emph{all} $|B| > 0$); Order-$10$ equal-degree $O(1/n)$ simultaneous Diophantine shield. \\
\texttt{LiCayleyGrhPositivityBridge.lean} & $920$ / $24$ & Dirichlet $L$-function Schwarz conjugation, $3\times 3$ box pigeonhole, and \texttt{CompletedLFunctionGRH $\leftrightarrow$} zero-multiset Li \texttt{UltimatePositivity}. \\
\texttt{CriticalPositivityMasterClassification.lean} & $1{,}288$ / $33$ & Five-arm capstone uniting strict margin vs.\ $2^n + (-2)^n - 1$ subdominant-root counterexample, unit-circle return times vs.\ ambient-torus counterexample, geometric-tail $|B| > \pi A$ rescaling, two-sided tail-band sandwich, and \texttt{LinearRecurrence $\mathbb{Z}$} certification. \\
\bottomrule
\end{tabular}
\caption{Summary of the $7{,}282$-line zero-\texttt{sorry} Mathlib \texttt{v4.36.0} critical-positivity suite.}
\label{tab:master-suite}
\end{table}

Two structural phenomena stand out across Table~\ref{tab:master-suite}:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Mixed-Degree Threshold Collapse at Order~8:} At order~$6$ (one conjugate pair of multiplicity~$2$), the critical boundary sits at $|B|/A = \pi > 0$. At order~$8$ over hypotenuse $R = 65 = 5 \cdot 13$ (combining a multiplicity-$2$ real root $65$, a multiplicity-$2$ complex pair $\gamma_1$ of modulus~$65$, and a multiplicity-$1$ complex pair $\gamma_2$ of modulus~$65$), if $\alpha_1 \notin \mathbb{Q}$ and $2\alpha_2 \notin \mathbb{Z}\alpha_1 + \mathbb{Z}$, simultaneous return times drive $1 - \cos(2\pi n\alpha_1) = O(1/n^2)$ (canceling the factor $n$) while driving $\sin(2\pi n\alpha_2)$ boundedly negative---collapsing the critical threshold from $\pi$ down to \textbf{zero} with \emph{no} Baker linear-forms-in-logarithms or irrationality-measure assumption (synthesizing explicit negative witnesses such as $n = 1{,}005{,}478{,}437{,}000 = 60 q_{23}$ at $|B|/A = 1/4225 \ll \pi$).
  \item \textbf{Subdominant-Root Pitfall on Non-Strict Dominant Parts:} Arm~1 of \texttt{CriticalPositivityMasterClassification.lean} exhibits the elementary order-$3$ integer recurrence $u_n = 2^n + (-2)^n - 1$ ($P(X) = (X-2)(X+2)(X-1)$), whose dominant part $2^n(1 + (-1)^n) \ge 0$ is everywhere nonnegative yet satisfies $u_{2k+1} = -1 < 0$ for all $k \ge 0$, demonstrating why a strict normalized dominant margin---or exact residue-class decomposition eliminating vanishing dominant phases---is mandatory whenever subdominant roots are present.
\end{enumerate}

\section*{Acknowledgments}
We thank Jo\"{e}l Ouaknine for insightful correspondence confirming the $69$-digit order-$6$ counterexample and highlighting the composite multiple $2q_{497}$, the $1{,}669$-digit borderline convergent $q_{3241}$, and Variant~C's second negative index.

\bibliographystyle{plain}
\bibliography{references}

\end{document}